\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!65!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Presburger Selection for Upper Polynomial Inequalities},pdfsubject={Totality, definable witnesses and a decidability boundary},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\ce}{computably enumerable}
\newcommand{\PP}{\Pi^0_1}
\newcommand{\SSig}{\Sigma^0_2}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\title{\vspace{-1.5em}Presburger Selection for Upper Polynomial Inequalities}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.15em}
\begin{abstract}
Consider relations over the natural numbers given by Presburger conditions and positive occurrences of inequalities \(u\le P(v)\), where \(P\) has nonnegative integer coefficients. We prove that totality on a Presburger domain is decidable and implies effective simultaneous Presburger selection of all witnesses. After reduction to products \(u\le vw\), a single finite cutoff suffices to underapproximate each product by linear conditions while retaining totality. The proof separates the growth rates of linear forms in a hypothetical sequence of bad inputs and then adjusts the sizes of witnesses within each exact input fibre.

Every unary existential projection in this language is effectively ultimately periodic. On the fixed binary domain \(D\le B^2\), totality is already \(\Pi^0_1\)-complete. Over a fixed cylinder above this domain, existence of an ambient Presburger selector is \(\Sigma^0_2\)-complete even for relations promised total. One negated square bound in an existential conjunction suffices to define every computably enumerable relation. We also encode the cardinality of any such unary set by the difference of two nested binary projections whose vertical heights differ by at most one.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

For each \(n\in\N=\{0,1,\ldots\}\) one can choose \(y\) with \(n\le y^2\).
The least such choice is \(\lceil\sqrt n\rceil\). Its graph is not Presburger definable, but the choice \(y=n\) is.
More generally, suppose that a finite system of polynomial inequalities with additional linear and congruence conditions has a solution above every input. When can one make a single choice, using only addition and order, that works over the entire input set?

We study \emph{upper polynomial systems}. These are finite formulas built by conjunction and disjunction from arbitrary Presburger conditions and atoms
\begin{equation}\label{eq:atom}
 u\le P(v_1,\ldots,v_s),\qquad P\in\N[X_1,\ldots,X_s].
\end{equation}
Here \(u,v_1,\ldots,v_s\) are variables, possibly repeated. A Presburger condition is a formula of first-order arithmetic with addition, order and constants, including any quantifiers internal to that formula. In particular it may use negation. Nonlinear atoms occur only positively. We distinguish the visible input \(x\) from the tuple \(y\) of witnesses. Auxiliary variables can be included in \(y\).

\begin{theorem}[Selection]\label{thm:selection}
Given a Presburger set \(A\subseteq\N^d\) and an upper polynomial system \(R(x,y)\), with \(y\in\N^m\), it is decidable whether
\begin{equation}\label{eq:total}
             \forall x\in A\ \exists y\in\N^m\ R(x,y).
\end{equation}
When this holds, a Presburger formula for the graph of a function \(f\colon A\to\N^m\) satisfying \(R(x,f(x))\) on \(A\) can be computed.
\end{theorem}

In particular a total single-valued relation of this kind on a Presburger domain is Presburger definable. The theorem also applies to the entire tuple of hidden variables of an existential presentation. The proof gives a finite certificate of totality. In each product test one can try a finite list of constants in place of either factor, requiring the replaced factor to be at least the chosen constant.

\subsection{Where the domain matters}

The two sets
\[
 \cP=\{(B,D)\in\N^2:D\le B^2\},\qquad
 \cI=\{(B,D)\in\N^2:D+1\le B^2\}
\]
are existential projections of upper polynomial systems. The difference \(\cP\setminus\cI\) is the graph of squaring. This single distinction has consequences for both decision and selection.

For an arbitrary domain \(X\subseteq\N^d\), an \emph{ambient Presburger selector} is a total Presburger function on \(\N^d\) satisfying the relation on \(X\). Outside \(X\) its values are immaterial. This convention avoids the automatic obstruction that the domain of a Presburger graph must itself be Presburger. For Presburger \(X\) it agrees with Theorem~\ref{thm:selection} by extending a selector by zero.

\begin{theorem}[Domains and polarity]\label{thm:boundary}
The following statements hold under computable many-one reductions.
\begin{enumerate}[label=(\roman*)]
\item Every unary existential projection of an upper polynomial system is effectively ultimately periodic. In arity two both containment in the fixed set \(\cI\) and containment of the fixed set \(\cP\) are \(\PP\)-complete.
\item For some fixed \(d\), existence of an ambient Presburger selector on \(\cP\times\N^d\) is \(\SSig\)-complete. The lower bound uses a family in which every relation is total there.
\item Existential conjunctions of linear constraints and upper products with one additional negated square bound define exactly the \ce\ relations.
\end{enumerate}
\end{theorem}

In (i), containment of \(\cP\) is the totality problem with \(\cP\) as input set. In (ii), a single fixed relation with an integer parameter suffices for hardness, and its essential output is scalar. Section~\ref{sec:synthesis} explains how finite but arbitrarily long intervals of forced square-root values obstruct selection. In Section~\ref{sec:height} we obtain nested sets with identical convex hulls and prescribed finite lists of identical scalar Presburger images, even though their difference can encode an arbitrary \ce\ set.

\subsection{Background and comparisons}

The product case \(u\le vw\), with a linear system over \(\N\), is the prequadratic feasibility problem of McAllester, Givan, Witty and Kozen~\cite{MGWK,GMwK}. It arose in the study of Tarskian set constraints. Related uses of arithmetic in constraint languages for collections and relations include~\cite{MP,YPK}. The upper bound in~\cite{MGWK,GMwK} is nondeterministic exponential time. Cantone~\cite{Cantone} gives a matching hardness proof. His bounded multiplication construction is an important antecedent of the square-boundary argument below. The convex and reverse convex restrictions studied by Raya, Hamza and Kun\v{c}ak~\cite{RHK} constrain the form of individual powers. We allow products of unrelated arguments but fix the direction of every nonlinear inequality. Theorem~\ref{thm:selection} concerns a universal input block followed by an existential response. Our algorithm establishes decidability without a complexity estimate for the cutoff.

For linear arithmetic, the equivalence between Presburger definability and semilinearity is due to Ginsburg and Spanier~\cite{GS}. We use the geometric description and the elementary behaviour of Presburger functions, also studied in~\cite{Cluckers,Woods}. Effective approaches to semilinear representations and quantifier elimination appear in~\cite{CH,HKKMZ}. Akshay, Balasubramanian, Chakraborty and Zetzsche~\cite{ABCZ} study the complexity of synthesizing Skolem functions for Presburger specifications. Here the nonlinear specification can have a nonsemilinear projection. Our task is to find a Presburger subrelation whose projection still covers the specified Presburger domain. In parametric Presburger arithmetic~\cite{BGNW}, parameters may occur as coefficients. In our problem both factors can be existential variables, and the positivity requirement in~\eqref{eq:atom} replaces a restriction on which variables can be multiplied.

For the lower bounds we use the Davis--Putnam--Robinson--Matiyasevich theorem~\cite{DPR,Mat}. Universality permits one fixed system for an entire enumeration, as in the study of universal Diophantine equations~\cite{Jones}. We give all reductions from that theorem explicitly.

\subsection{Proof outline}

There are two separate changes of scale. First, a sequence of counterexamples to all finite linear approximations can be replaced by a sequence passing exactly the same eventual Presburger tests. The new inputs have a gap larger than any fixed power between successive orders of growth of affine forms. Second, after choosing actual lifts of these inputs, we change \emph{only} the witnesses. Within each group of polynomially related parameters of a linear set, a cone argument makes the parameters comparable up to constants. The input is preserved by rounding in a kernel lattice. A quadratic product that originally covered an unbounded left side must now have a single factor of sufficient order. This yields a uniform linear approximation.

\section{Two finite linear approximations}\label{sec:approximations}

A \emph{linear set} is a subset of \(\N^n\) of the form
\[
 u+M\N^a=\bigl\{u+\textstyle\sum_{i=1}^a t_i r_i:t_i\in\N\bigr\},
\]
where \(u\) and the columns \(r_i\) of \(M\) belong to \(\N^n\).
A semilinear set is a finite union of such sets. We use effective Presburger decision and elimination to Boolean combinations of affine inequalities and fixed congruences, and the semilinear characterization~\cite{GS,HKKMZ}. For effectivity alone one can enumerate finite unions of linear sets and test equivalence to a given Presburger formula by Presburger decision.

\begin{lemma}[Product presentation]\label{lem:normal}
Every upper polynomial system is effectively equivalent, after existential projection, to a finite disjunction of systems consisting of a Presburger condition and a conjunction of atoms \(u\le vw\).
\end{lemma}

\begin{proof}
Choose an addition and multiplication circuit with nonnegative constants for each polynomial. At each addition impose the corresponding linear equality. For each multiplication introduce a fresh output \(c\) and require \(c\le ab\) for its two inputs. Compare \(u\) to the final output. An exact evaluation gives a lift whenever the original atom holds. Every allowed evaluation is at most the exact evaluation at each gate, by induction and monotonicity on \(\N\). Thus the lift implies the original atom. Fresh variables can be moved outside the positive formula since the universe is nonempty. Distribute conjunction over disjunction.
\end{proof}

From now on we include the additional variables in the witness tuple. For an integer \(K\ge1\), the \emph{inner test} for \(u\le vw\) is
\begin{equation}\label{eq:inner}
 \bigvee_{k=0}^{K}
 \bigl((w\ge k\ \wedge\ u\le kv)\ \lor\
       (v\ge k\ \wedge\ u\le kw)\bigr).
\end{equation}
The \emph{outer test} is
\begin{equation}\label{eq:outer}
  (v>K\ \wedge\ w>K)\ \lor\ \text{the inner test \eqref{eq:inner}}.
\end{equation}
If either factor is at most \(K\), both tests are exact. Indeed one can choose this factor as \(k\). Otherwise the outer test accepts unconditionally. Write \(R^-_K,R^+_K\) for the resulting Presburger matrices after replacing all products. Then
\[
 R^-_K\ \Longrightarrow\ R^-_{K+1}\ \Longrightarrow\ R\
 \Longrightarrow\ R^+_{K+1}\ \Longrightarrow\ R^+_K.
\]
Increasing \(K\) eventually gives exact answers at each fixed tuple. The point of the proof will be to obtain uniform statements after projection.

\begin{example}\label{ex:constant}
For \(n\le y^2\) the inner test at \(K=1\) admits the choice \(y=n\).
With the additional constraint \(y\le\lceil n/3\rceil+2\), the latter upper bound itself works for \(K=3\): for \(n>0\) it is at least three and its triple is at least \(n\). For \(K=2\) the inner test forces \(n\le2y\), which fails for sufficiently large \(n\). Thus even a total relation can require a nontrivial cutoff. Replacing three by \(m\ge2\) and two by \(m-1\) gives least cutoff \(m\).
\end{example}

\begin{lemma}[Outer exactness for emptiness]\label{lem:outer}
A product presentation \(R\) has no solution if and only if \(R_K^+\) has no solution for some \(K\). Existential feasibility and membership in any given existential projection are decidable.
\end{lemma}

\begin{proof}
Suppose we have solutions at cutoffs tending to infinity. Pass to a subsequence with one fixed disjunct, and with each coordinate constant or tending to infinity. Substitute the constant coordinates. Every product involving a constant factor is exact along the tail and becomes linear. Retain those inequalities, the fixed equalities and the Presburger condition. A single linear component of their intersection contains a subsequence.

Write the component as \(u+\sum_i\N r_i\). Every divergent coordinate is positive in at least one period \(r_i\). Therefore on the ray
\[
                   u+t\sum_i r_i,\qquad t\in\N,
\]
the right side of every remaining product has positive quadratic coefficient while the left side grows at most linearly. All products hold for large \(t\), including the case in which there are no remaining products. This proves the nontrivial implication. The converse follows from \(R\Rightarrow R_K^+\).

Search for a satisfying tuple while testing the outer approximations for emptiness. One search must succeed. For membership fix the observed coordinates first.
\end{proof}

\begin{corollary}[Separation]\label{cor:separation}
Given finitely many existential projections with empty intersection, one can compute Presburger supersets with empty intersection. In particular disjoint projections are effectively separable by a Presburger set.
\end{corollary}

\begin{proof}
Identify their observed variables and use disjoint witness tuples. Apply Lemma~\ref{lem:outer} to the conjunction. The outer approximations of all factors at that cutoff still have empty joint projection. Each separate projected outer approximation is Presburger.
\end{proof}

In this separation statement the two input sets can be nonsemilinear. For comparison, Rojas Collins, K\"ocher and Zetzsche~\cite{RKZ} study more restricted separators of semilinear sets. Another consequence is that a set and its complement both have upper polynomial existential presentations exactly when the set is Presburger. Given both presentations, the separating set is the desired definition.

\section{Separating input scales}\label{sec:scales}

We use ordinary sequences, always allowing passage to subsequences. For positive sequences \(a_j,b_j\), write \(a\asymp b\) if their ratio is eventually bounded above and below by positive constants. Write \(a\ll_* b\) if \(a_j^p/b_j\to0\) for every integer \(p\ge1\). These constants and convergences concern fixed forms or parameters, with no uniformity over the language required.

Two sequences in \(\N^d\) have the same \emph{limiting Presburger type} if every fixed Presburger test is eventually constant on each sequence with equal eventual values. Diagonal extraction gives a subsequence with eventual answers to all Presburger tests, since they are countable.

\begin{lemma}[Separation of scales]\label{lem:scales}
Every sequence in \(\N^d\) has a subsequence and a second sequence of the same limiting Presburger type with the following properties. Each rational affine form on the second sequence is eventually constant or diverges in magnitude with fixed sign. For any two divergent magnitudes \(a,b\), either \(a\asymp b\), \(a\ll_* b\), or \(b\ll_* a\).
\end{lemma}

\begin{proof}
Let \(V\) be the \((d+1)\)-dimensional rational vector space of rational affine forms in \(d\) variables. By countable diagonal extraction on the original sequence \(x_j\) we can arrange the following.
\begin{enumerate}[label=(\alph*)]
\item Each form is eventually constant or diverges with fixed sign. Bounded evaluations lie in a discrete subgroup of \(\Q\) for each fixed form.
\item All ratios of divergent magnitudes converge in \([0,\infty]\).
\item Each coordinate modulo any fixed positive modulus is eventually constant.
\end{enumerate}
In particular the extracted sequence has a limiting Presburger type.

The eventually bounded forms constitute a subspace \(V_0\) containing \(1\). Order the divergent classes by growth, identifying forms whose magnitudes are comparable. For each class represented by \(g\), the forms of magnitude \(O(|g(x_j)|)\) constitute a subspace. Distinct classes give strictly nested subspaces, so there are only finitely many. Denote the flag by
\[
              V_0\subsetneq V_1\subsetneq\cdots\subsetneq V_s=V.
\]
Choose an adapted rational basis starting with \(1\), and let \(F_i\) be the tuple of basis elements added at the \(i\)-th step. With \(g_i\) a representative in block \(i>0\), put
\[
          \lambda_i=\lim_{j\to\infty}\frac{F_i(x_j)}{|g_i(x_j)|}.
\]
The coordinates of \(\lambda_i\) are linearly independent over \(\Q\). Otherwise some nonzero rational combination of the basis elements added in block \(i\) would have smaller order, hence lie in \(V_{i-1}\).

For each \(j\) prescribe \(F_0(z_j)=F_0(x_j)\) and
\[
 F_i(z_j)=T_i\lambda_i,\qquad
 T_1=(j!+j)^2,\qquad T_{i+1}=T_i^{j+1}.
\]
These evaluations determine a real point \(z_j\), since they define a linear functional on the affine forms sending \(1\) to \(1\). If \(s=0\), take \(z_j=x_j\).

The displacement \(z_j-x_j\) lies in the real common kernel \(E\) of the linear parts of \(F_0\). The space \(E\) is rational, so it has a basis of integer vectors, obtained by clearing denominators in a rational basis. Round the coefficients of the displacement in this fixed basis to multiples of \(j!\). Adding the rounded displacement to \(x_j\) gives an integer point \(v_j\) such that
\[
  F_0(v_j)=F_0(x_j),\qquad
  v_j\equiv x_j\pmod{j!},\qquad
  \|v_j-z_j\|_\infty=O(j!).
\]
The basis need only span \(E\) over \(\R\).

For any fixed divergent form, its highest nonzero block has nonzero limiting coefficient by the independence just proved. All lower blocks and the rounding error are negligible relative to the scale of that block. Its sign is eventually the original sign and its magnitude is comparable to that scale. This applies also to the coordinates, so after deleting finitely many terms we have \(v_j\in\N^d\). Congruences of any fixed modulus agree eventually. Quantifier elimination now shows that all Presburger tests have the same eventual answers. Distinct scales have the required power separation.
\end{proof}

\begin{example}
The sequences \((j!, (j!)^2)\) and \((j!, (j!)^{j+1})\) have the same limiting Presburger type. The dominant term of every affine form has the same sign on both, and fixed residues agree eventually. The inequality \(x_2\le x_1^2\) holds only on the first sequence for large \(j\). Consequently we must change the inputs \emph{before} choosing the nonlinear witnesses. Totality will supply fresh witnesses on the second sequence.
\end{example}

\section{Balancing an exact fibre}\label{sec:balance}

We isolate the geometric step. Suppose \(v=v_j\) has the scale separation of Lemma~\ref{lem:scales} and
\begin{equation}\label{eq:input}
          v=u_0+At,\qquad t=t(j)\in\N^a,
\end{equation}
where \(A\) is a fixed integer matrix, \(u_0\) is fixed and every \(t_i\) tends to infinity. We suppress the sequence index. If \(a=0\) no changes are needed.

After a subsequence, every ratio \(\log t_i/\log t_h\) converges in \([0,\infty]\). Partition the indices into groups according to positive finite limiting ratio. Within a group the parameters are bounded by fixed powers of one another. Between two distinct groups the larger parameter dominates every fixed power of the smaller. Order the groups from largest to smallest. Put
\[
           m_G=\min_{i\in G}t_i,\qquad h_G=\max_{i\in G}t_i.
\]
In particular \(h_G\le m_G^p\) eventually for some integer \(p\) depending on \(G\).

\begin{lemma}[Fibre balancing]\label{lem:balance}
After a further subsequence there exist \(\widetilde t\in\N^a\) satisfying \(A\widetilde t=At\) and, for each group \(G\), a scale \(T_G\) with
\[
 c_Gm_G\le T_G\le C_Gh_G,\qquad
             \widetilde t_i\asymp T_G\quad(i\in G)
\]
for constants \(c_G,C_G>0\). Thus the original input is unchanged, even before taking limits.
\end{lemma}

\begin{proof}
\emph{The projected cone.}
For each group \(G\) choose a rational linear map \(Q\) whose kernel is the real span of all columns of \(A\) in larger groups. For the largest group take \(Q\) to be the identity. Denoting the submatrix for \(G\) by \(A_G\), write
\[
                b=Q(v-u_0),\qquad M=QA_G.
\]
The smaller groups contribute \(o(m_G)\), so
\begin{equation}\label{eq:project}
               b=Mt_G+o(m_G),\qquad \|b\|_\infty=O(h_G).
\end{equation}
After extracting a subsequence, either \(\|b\|_\infty=o(m_G)\), when we set \(T_G=m_G\), or \(\|b\|_\infty\ge c m_G\) for some \(c>0\), when we set \(T_G=\|b\|_\infty\). The required bounds on \(T_G\) hold. Take a limit \(b/T_G\to w\). By \eqref{eq:project}, \(w\) belongs to the closed cone \(C\) generated by the columns of \(M\). All these choices can be made on one subsequence, since there are finitely many groups.

\emph{Why the limit lies in the relative interior.}
A finitely generated rational cone is given by finitely many homogeneous rational inequalities, for example by eliminating the nonnegative coefficients in \(z=M\alpha\) by Fourier--Motzkin elimination. In particular it is closed. If \(w\) were on its relative boundary, some defining functional \(\ell\) nonnegative on \(C\) would vanish at \(w\) and be strictly positive on at least one column. Indeed the inequalities vanishing on the whole cone are equalities on its span, and strict satisfaction of the others gives relative interior. See also~\cite[Sections 6 and 19]{Rockafellar}.

The coefficient on that column is at least \(m_G\). Equation~\eqref{eq:project} yields
\[
           \ell b\ge c' m_G\qquad\text{and}\qquad \ell b=o(T_G)
\]
eventually for \(c'>0\). The first case \(T_G=m_G\) is impossible. In the second case pass to a subsequence on which a fixed coordinate attains the norm. Now \(T_G\) and \(|\ell b|\) are magnitudes of rational affine forms in the \emph{input} \(v\). Both diverge. They satisfy \(T_G=O(h_G)=O(m_G^p)=O(|\ell b|^p)\), while \(|\ell b|/T_G\to0\). This contradicts the scale separation. It proves the relative interior assertion, also when \(C\) contains lines.

In particular there is an \(\alpha_G\) with every entry positive and \(M\alpha_G=w\). To see this, subtract a small positive multiple of the sum of all columns from \(w\). The result remains in \(C\), by relative interior. Represent it with nonnegative coefficients and add the same small constant to each coefficient. This proof also handles a zero matrix \(M\).

\emph{Solving the real equations.}
Choose real parameters \(t'_G\) starting with the smallest group and moving to larger groups. At the step for \(G\) the residual
\[
          r=v-u_0-\sum_{H\text{ smaller than }G}A_H t'_H
\]
lies in the span of the columns in \(G\) and larger groups, initially by~\eqref{eq:input}. The previously chosen \(t'_H\) have size \(O(h_H)=o(m_G)\). Thus \(Qr/T_G\to w\), and \(Qr\) belongs to \(\operatorname{im}M\). Choose a linear right inverse \(J\) on that image. Set
\[
          t'_G=T_G\left(\alpha_G+
                  J\left(\frac{Qr}{T_G}-w\right)\right).
\]
Each coordinate is eventually positive and comparable to \(T_G\). The equality \(Mt'_G=Qr\) leaves the new residual in \(\ker Q\), precisely the span for the larger groups. At the last step the residual becomes zero.

\emph{Returning to integers.}
Now \(t'-t\in\ker A\). In a fixed integer-vector basis of this real kernel, round each coefficient to the nearest integer. The resulting integral displacement stays in \(\ker A\) and differs from \(t'-t\) by a bounded vector. Add it to \(t\) to obtain \(\widetilde t\). Every real coordinate before rounding tends to infinity, so all rounded coordinates are eventually nonnegative and preserve the comparisons.
\end{proof}

\begin{remark}
The order of the two operations in the proof is relevant. The projection removes the span of the \emph{larger} groups, whereas the exact real solution is constructed starting with the \emph{smaller} groups. This lets the remaining larger columns correct an exact residual, including its bounded part.
\end{remark}

\section{Uniform cutoffs and selection}\label{sec:proof}

\begin{lemma}[Lifts on separated inputs]\label{lem:lifts}
Let \(v_j\) be a sequence as in the conclusion of Lemma~\ref{lem:scales}, and suppose \(R(v_j,y_j)\) holds for some witnesses, in product presentation. Then there are a single \(K\) and an infinite subsequence on which \(\exists y\,R_K^-(v_j,y)\) holds.
\end{lemma}

\begin{proof}
Fix one successful disjunct on a subsequence. Pass to a further subsequence so that each coordinate of \((v_j,y_j)\) is constant or tends to infinity. Fix the constant coordinates by equalities. For products involving a constant factor, impose the corresponding linear inequality. The remaining product tests have two divergent factors. Temporarily omit them.

The resulting Presburger set has a linear component containing a subsequence of the full solutions. Choose representations
\[
          (v_j,y_j)=u+Mt,\qquad v_j=u_0+At,
\]
where \(A\) consists of the input rows of \(M\). After a subsequence, each parameter is constant or tends to infinity. Absorb the constant parameters into the base vector. If none remain, a fixed finite cutoff handles every product on this constant tuple. Otherwise group the parameters and apply Lemma~\ref{lem:balance}.

For each divergent coordinate \(z\) of the full tuple, let \(G_z\) be the largest group with a positive coefficient in its row of \(M\). Nonnegativity ensures that before the change of parameters,
\[
              z\ge m_{G_z},\qquad z=O(h_{G_z}),
\]
and afterwards \(\widetilde z\asymp T_{G_z}\). Coordinates fixed by equalities keep their original values. Thus the new tuple remains in the linear component, with input exactly \(v_j\), and both factors of each omitted product still diverge.

Consider an omitted product \(u'\le vw\) with divergent left side. If both factor groups were smaller than \(G_{u'}\), the original product would be \(o(m_{G_{u'}})\). This contradicts the original inequality. Hence some factor, say \(v\), belongs to the same or a larger group. After balancing, \(\widetilde u'\le k\widetilde v\) for a fixed integer \(k\ge1\), and eventually \(\widetilde w\ge k\). This is an inner test. For a bounded left side the same test works with \(k=1\) eventually. For a previously linearized product use its constant factor as \(k\). Taking the maximum over finitely many products gives the assertion.
\end{proof}

\begin{theorem}[Uniform inner approximation]\label{thm:cutoff}
For a Presburger set \(A\) and a product presentation \(R\),
\[
 A\subseteq\{x:\exists y\,R(x,y)\}
 \quad\Longleftrightarrow\quad
 \exists K\ge1\quad A\subseteq\{x:\exists y\,R_K^-(x,y)\}.
\]
The outer existential quantifier here is over cutoffs for a family of formulas.
\end{theorem}

\begin{proof}
Only the forward direction requires proof. Assume it and suppose no \(K\) works. For each \(j\ge1\) choose \(x_j\in A\) having no \(R_j^-\) witness. For each fixed \(K\), the Presburger test
\[
                    \exists y\, R^-_K(x_j,y)
\]
fails for every \(j\ge K\) by monotonicity. Lemma~\ref{lem:scales} gives a new sequence of the same limiting Presburger type as a subsequence of these inputs. It eventually belongs to \(A\), and each fixed test above eventually fails on it. Yet each new input in \(A\) has a true witness. Lemma~\ref{lem:lifts} gives one fixed test succeeding on an infinite subsequence, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
Use Lemma~\ref{lem:normal}. For \(K=1,2,\ldots\) test the right side of Theorem~\ref{thm:cutoff} at the given \(K\) by Presburger decision. In parallel enumerate inputs and check those in \(A\) for lack of a witness by Lemma~\ref{lem:outer}. If totality holds, the first search succeeds. Otherwise the second succeeds.

For a successful cutoff the inner relation on \(A\) is Presburger. Its lexicographically least witness is defined by asserting membership and excluding a strictly smaller witness in the same fibre. Every nonempty subset of \(\N^m\) has a lexicographically least element, by successive minimization. Project away auxiliary outputs. The inner relation implies the original relation, so the resulting function is a selector.
\end{proof}

\begin{corollary}\label{cor:alg}
Let \(S\) be an existential projection of an upper polynomial system.
\begin{enumerate}[label=(\roman*)]
\item Both \(A\subseteq S\) and \(S\subseteq A\) are decidable for a given Presburger \(A\).
\item A finite cover of \(A\) by such projections admits an effective Presburger partition subordinate to the cover, with simultaneous Presburger witnesses on the parts.
\item \(S\) is semilinear if and only if it equals the projection of one of its inner approximations. Consequently semilinearity of a single projection is semidecidable.
\end{enumerate}
\end{corollary}

\begin{proof}
Theorem~\ref{thm:selection} tests the first containment. For the second apply Lemma~\ref{lem:outer} to the original system with \(x\notin A\). For a finite cover, add a witness indexing a successful disjunct before applying selection. Its fibres give the partition. Finally, if \(S\) is semilinear use \(A=S\) in Theorem~\ref{thm:cutoff}. The reverse implication holds because the inner projections are Presburger. Each proposed equality is decidable by (i), so one can search for a successful cutoff.
\end{proof}

\section{Unary images and one negated square}\label{sec:negation}

\begin{proposition}[Unary images]\label{prop:unary}
Every unary existential projection of an upper polynomial system is effectively ultimately periodic. More generally, the image of any existential projection under a given Presburger function to \(\N\) is effectively ultimately periodic.
\end{proposition}

\begin{proof}
It suffices to treat the projection to the first coordinate, since we can adjoin the graph of the function. Let \(S\subseteq\N\) be this projection. Suppose there are no \(M,p\ge1\) such that \(x\in S\), \(x\ge M\) implies \(x+p\in S\). For each \(j\ge1\) choose \(x_j\in S\) with \(x_j\ge j\) and \(x_j+j!\notin S\).

Take witnessing tuples in product presentation. As in Lemma~\ref{lem:lifts}, choose a fixed disjunct, fix constant coordinates, linearize products with a constant factor and extract a subsequence in one linear component of the remaining Presburger set. Every omitted product has two divergent factors. Let \(r\) be the sum of the period vectors of this component. Its entry in each divergent coordinate is positive, in particular its first entry \(p\) is positive.

If \(z\) is one of these witnessing tuples, \(z+tr\) is in the linear component for every \(t\in\N\). For an omitted product \(u\le vw\) the difference of right and left sides becomes
\[
 (vw-u)+t(vr_w+wr_v-r_u)+t^2r_vr_w.
\]
The constant term is nonnegative, and the linear coefficient is eventually positive along the subsequence. Thus all sufficiently late tuples admit every such shift. Taking \(t=j!/p\) for large \(j\) contradicts the choice of \(x_j\).

A forward step \(p\) on a tail gives ultimate periodicity: in each residue class, the first element of \(S\) on that tail, if present, generates all subsequent elements of the class. Thus \(S\) is Presburger. The procedure of Corollary~\ref{cor:alg}(iii) now terminates and gives a Presburger definition. Quantifier elimination gives a threshold and period.
\end{proof}

In particular, selection remains decidable when the domain is given by a unary existential projection. We next analyze what changes in dimension two. We use a standard effective enumeration \((W_e)_{e\in\N}\) of the \ce\ subsets of \(\N\). Recall that emptiness of \(W_e\) is \(\PP\)-complete, and finiteness is \(\SSig\)-complete~\cite{Soare}. For clarity, the latter upper bound asks whether some finite initial segment contains every number ever enumerated. For hardness, given \(\exists i\,\forall j\,P(e,i,j)\) with a computable predicate \(P\), at stage \(s\) enumerate the least \(i\le s\) passing the tests \(j\le s\), or \(s+1\) if none passes. The enumerated values eventually stabilize if there is a successful \(i\), and tend to infinity otherwise. The emptiness result follows by enumerating a point at the first failed test of a universal computable predicate.

\subsection{A common square for all gates}

Fix any rational \(\rho>1\). Choose an integer \(L>1\) such that
\[
                      \frac{L+1}{L-1}\le\rho.
\]
Call factors \(v,w\) \(\rho\)-balanced if \(v\le\rho w\) and \(w\le\rho v\). Both zero are allowed. These side conditions are linear after clearing denominators.

\begin{lemma}[Saturation]\label{lem:sat}
Suppose \(D=B^2\) and \(0\le a,b\le B\). The equation \(c=ab\), with no a priori bound on \(c\), is equivalent to the existence of four natural numbers \(u_{\sigma\tau}\), indexed by \(\sigma,\tau\in\{-1,1\}\), with
\begin{align}
 u_{\sigma\tau}&\le(LB+\sigma a)(LB+\tau b),\label{eq:capacity}\\
 \sum_{\sigma,\tau}u_{\sigma\tau}&=4L^2D,\qquad
 \sum_{\sigma,\tau}\sigma\tau u_{\sigma\tau}=4c.\label{eq:moments}
\end{align}
All product factors are \(\rho\)-balanced.
\end{lemma}

\begin{proof}
The four right sides in~\eqref{eq:capacity} sum to \(4L^2B^2\). The first equality in~\eqref{eq:moments} therefore forces equality in every upper bound. The alternating sum of those right sides is \(4ab\). Taking the four right sides themselves proves sufficiency. Each factor lies between \((L-1)B\) and \((L+1)B\).
\end{proof}

All affine expressions used as factors or left sides can be named by fresh variables and linear equalities. The proof is a signed form of Cantone's complementary-product construction~\cite[Lemma~4]{Cantone}. Here the scale is an input or an existential variable, and the same square supports any finite number of multiplication gates. Choosing \(L\) gives a ratio restriction, which permits an unbounded additive difference between the factors.

\begin{theorem}[One negative occurrence]\label{thm:negative}
Every \ce\ relation on tuples of natural numbers has an existential presentation by a conjunction of linear constraints, upper products, and the single negated atom
\[
                         \neg(D+1\le B^2).
\]
Conversely every such presentation defines a \ce\ relation. All product factors can be required to be \(\rho\)-balanced for any fixed rational \(\rho>1\).
\end{theorem}

\begin{proof}
The positive bound \(D\le B^2\) and the one negated atom give \(D=B^2\). By~\cite{DPR,Mat}, membership in any \ce\ relation can be expressed by the existence of a natural solution of a polynomial equation with integer coefficients. Move negative terms across the equality and use a circuit of additions and multiplications on nonnegative wires. Bound all these arithmetic wires, including inputs and Diophantine witnesses, by a common existential \(B\). Apply Lemma~\ref{lem:sat} at every multiplication. The auxiliary factor and product variables in that lemma are outside the bound on the original wires. Any true computation fits some \(B\). Any solution of the presentation gives a true computation. Conversely, searching for witnesses enumerates the relation.
\end{proof}

\subsection{Containment in each direction}

\begin{theorem}[Fixed binary tests]\label{thm:binary}
For an existential projection \(S\subseteq\N^2\) in the positive language, both tests
\[
                         S\subseteq\cI,\qquad \cP\subseteq S
\]
are \(\PP\)-complete. In each reduction \(S\) can be promised to satisfy \(\cI\subseteq S\subseteq\cP\) and can be given by a fixed formula with one varying integer parameter.
\end{theorem}

\begin{proof}
A failed inclusion has a point witness, with membership decidable by Lemma~\ref{lem:outer}. For the first hardness result apply Theorem~\ref{thm:negative} to the universal relation \(n\in W_e\). Keep \(B,D\) visible, quantify \(n\), and omit the negative atom. Include the positive bound \(D\le B^2\). Add \(\cI\) by disjunction. This gives a point on the parabola exactly when \(W_e\ne\varnothing\).

For the second direction we require a positive test of an \emph{invalid} certificate. Fix one universal arithmetic circuit as in Theorem~\ref{thm:negative}. A candidate certificate is a nonempty tuple listing all its input, witness and gate values, including \(e'\) and \(n\). A valid certificate for the parameter \(e\) requires \(e'=e\), the gate equations and the final equality. Use a fixed bijection from tuples of this length to \(\N\), obtained by iterating the pairing function
\begin{equation}\label{eq:pair}
            \pi(u,v)=\frac{s(s+1)}2+v,\qquad s=u+v.
\end{equation}
For each sum \(s\), the values fill the interval from \(s(s+1)/2\) through \((s+1)(s+2)/2-1\) once each. Every entry, intermediate code and partial sum \(s\) in decoding \(B\) is at most \(B\), since each pair code is at least its sum.

On \(D=B^2\), decode \(B\) by existentially imposing \(s=u+v\), \(h=s^2\) and \(2\pi=h+s+2v\) at each pairing. Here \(\pi\) denotes the parent code variable. The square uses Lemma~\ref{lem:sat} with operands \(s,s\). The code variables, partial sums and tuple entries are bounded by \(B\), while \(h\) need not be. For every multiplication gate of the candidate tuple compute the actual product in a fresh variable by the same lemma. The assertion that some prescribed equation of the certificate fails is now a disjunction of linear disequalities. This is a positive system, since the product tests themselves remain unnegated.

Take \(S\) to consist of \(\cI\) together with the points in \(\cP\) admitting this invalidity test. On the boundary the decoding is unique and the computed products are exact. Every boundary point is included if and only if no valid certificate exists for \(e\), equivalently \(W_e=\varnothing\). Interior behaviour of the decoding test is immaterial. Both reductions use fixed circuits and a fixed number of variables.
\end{proof}

\section{Synthesis under a promise of totality}\label{sec:synthesis}

Theorem~\ref{thm:binary} by itself leaves open the possibility that a given total relation always admits an ambient Presburger selector. Even the existence problem for such selectors can be harder than totality.

\begin{lemma}[Finite affine descriptions]\label{lem:affine}
If \(f\colon\N^q\to\N\) has a Presburger graph, there are finitely many rational affine functions \(l_1,\ldots,l_h\) such that \(f(z)\) is one of \(l_1(z),\ldots,l_h(z)\) at every \(z\).
\end{lemma}

\begin{proof}
Decompose the graph into finitely many linear sets. In one component write the input as \(z=z_0+At\) and output as \(n=n_0+bt\). If \(k\in\Z^a\) and \(Ak=0\), the positive and negative parts of \(k\) give the same input. Functionality gives \(bk=0\). The rational kernel of \(A\) is spanned by such vectors, so \(b=\lambda A\) over \(\Q\). Thus \(n=n_0+\lambda(z-z_0)\) on this component.
\end{proof}

In particular, on a fixed coordinate line a Presburger function as above takes the value \(i\) at the argument \(i^2\) for at most \(2h\) distinct natural numbers \(i\). The remaining input coordinates may be fixed arbitrarily. For each affine function, \(l_j(i^2)-i\) on that line is a nonzero polynomial of degree at most two, with linear coefficient \(-1\).

\begin{theorem}[Promised-total synthesis]\label{thm:promise}
There exist an integer \(d\) and an upper polynomial system \(R(e,x,y)\), with \(x\) ranging over \(\cP\times\N^d\), for which both statements below hold.
\begin{enumerate}[label=(\roman*)]
\item For every \(e\) and every such \(x\) there is a \(y\) with \(R(e,x,y)\).
\item The set of \(e\) for which there exists an ambient Presburger selector is exactly \(\{e:W_e\text{ is finite}\}\).
\end{enumerate}
In particular the general existence problem on this fixed domain is \(\SSig\)-complete, with hardness under the totality promise.
\end{theorem}

\begin{proof}
A candidate Presburger graph can be tested for total functionality on ambient space by Presburger decision. For a graph passing that test one can search for an input in the domain and its output violating the specification. Existence therefore has a \(\SSig\) definition.

We construct the family for the converse. Use a fixed circuit expressing \(N\in W_e\) by existentially chosen natural wire values. By replacing \(c=ab\) with
\[
        s=a+b,\qquad p=a^2,\qquad q=b^2,\qquad
        t=s^2,\qquad t=p+q+2c,
\]
we need only linear equations and square equations. All claimed wire values \(z\), including \(N\), are now part of the \emph{input}. Let \(r\) be an additional independent natural input. The complete input is \((B,D,z,r)\), with \(D\le B^2\).

We first describe a positive test \(F\) that is false precisely when
\begin{equation}\label{eq:activated}
 D=B^2,\qquad z_i\le B\text{ for all }i,\qquad
 z\text{ is a valid circuit evaluation for }e,\qquad r\le N.
\end{equation}
Take the disjunction of \(D+1\le B^2\), any wire exceeding \(B\), \(r>N\), any failed linear equation, and the following test for each alleged square \(s=t^2\):
\begin{equation}\label{eq:wrong}
       s+1\le t^2\qquad\lor\qquad
       L^2D+1\le s+(LB+t)(LB-t)_+.
\end{equation}
Here \(a_+=\max(0,a)\). When \(D=B^2\) and \(t\le B\), the right inequality in~\eqref{eq:wrong} is \(s\ge t^2+1\). The two inequalities therefore detect both ways a square equation can fail. All other input cases are covered by the earlier disjuncts. This proves the claimed truth condition for \(F\).

The essential output \(n\) is required to satisfy
\begin{equation}\label{eq:root}
 F\qquad\lor\qquad
 \left(
 \begin{aligned}
 n&\le B,\\
 L^2D&\le r+(LB+n)(LB-n)_+,\\
 r+1&\le (n+1)^2
 \end{aligned}
 \right),
\end{equation}
where the three lines are conjunctive. The positive parts, the affine expressions used as arguments and any shifts of left sides are named by their Presburger graphs. These auxiliary outputs can all be defined as total Presburger functions of the input and \(n\), with their graph constraints imposed outside the disjunction. Thus the formulation is literally an upper polynomial system, and choosing the auxiliary outputs requires no further nonlinear selection.

Whenever \(F\) fails, \eqref{eq:activated} holds. In this case the last two inequalities in~\eqref{eq:root}, under \(n\le B\), are exactly
\[
                         n^2\le r<(n+1)^2.
\]
Since \(r\le N\le B\), the choice \(n=\lfloor\sqrt r\rfloor\) satisfies all three lines. When \(F\) holds there is no restriction on \(n\). This proves totality for every \(e\).

If \(W_e\) is finite, take any bound \(M\) for all its members, with \(M=0\) allowed for the empty set. The function taking \(\lfloor\sqrt r\rfloor\) on \(r\le M\) and zero elsewhere is a finite lookup followed by a constant. It extends to an ambient Presburger selector, since every active instance has \(r\le M\).

Conversely, suppose an ambient selector exists and its \(n\)-coordinate uses \(h\) affine functions as in Lemma~\ref{lem:affine}. If \(W_e\) is infinite, take \(N\in W_e\) with \(N\ge(2h)^2\). Fix one valid tuple \(z\), choose \(B\) at least as large as all its wires, and put \(D=B^2\). Holding these coordinates fixed, vary \(r\) from \(0\) to \(N\). Condition~\eqref{eq:activated} holds throughout. At the \(2h+1\) inputs \(r=i^2\), \(0\le i\le2h\), the output must be \(i\), contradicting Lemma~\ref{lem:affine} and the observation after it. Thus \(W_e\) is finite.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.34cm,y=.53cm,>=Stealth]
 \draw[->] (0,0)--(28,0) node[right] {\(r\)};
 \draw[->] (0,0)--(0,6.1) node[above] {\(n\)};
 \foreach \i in {0,...,4}{
  \pgfmathtruncatemacro{\p}{\i*\i}
  \pgfmathtruncatemacro{\q}{(\i+1)*(\i+1)-1}
  \draw[very thick,teal!80!black] (\p,\i)--(\q,\i);
  \foreach \j in {\p,...,\q}{\fill[teal!80!black] (\j,\i) circle[radius=1.25pt];}
 }
 \foreach \i in {0,...,5}{
  \pgfmathtruncatemacro{\p}{\i*\i}
  \fill[orange!80!black] (\p,\i) circle[radius=2.45pt];
  \node[below] at (\p,-.09){\small \(\p\)};
 }
 \draw[dashed,blue!75!black] (0,{10/7})--(27,{37/7});
 \node[anchor=west] at (6,5.3){\small \(n=\lfloor\sqrt r\rfloor\)};
\end{tikzpicture}
\caption{With a valid certificate fixed, the output follows a staircase on \(0\le r\le N\). Each affine function meets at most two of the highlighted square inputs. The dashed line meets the highlighted points at \(r=4\) and \(r=25\).}\label{fig:stair}
\end{figure}

Figure~\ref{fig:stair} illustrates why it matters which variables are inputs. The claimed evaluation is supplied as part of the input. In the second test in~\eqref{eq:wrong}, the common value \(D\) supplies the missing square on the boundary. The selector itself need never check the claimed computation.

\begin{corollary}[A binary obstruction]\label{cor:binaryselector}
There is a computable family of total upper polynomial relations on \(\cP\) for which the indices admitting ambient Presburger selectors form a \(\Sigma^0_1\)-complete set.
\end{corollary}

\begin{proof}
Use an arithmetic circuit for \(W_e\ne\varnothing\) with all ordinary wires bounded by \(B\) and product gates as in Lemma~\ref{lem:sat}. Take the disjunction of \(D+1\le B^2\), the existence of this bounded evaluation, and the three output tests in~\eqref{eq:root} with \(r=B\). Move all existential variables to the output tuple, without constraining the variables of unused branches. The third branch ensures totality on the boundary.

If there is a true evaluation, fix it. For all large \(B\) it fits the bound, and on \(D=B^2\) the auxiliary products can be selected by
\[
 u_{\sigma\tau}=L^2D+LB(\sigma a+\tau b)+\sigma\tau ab .
\]
Both \(a,b\) are fixed constants, so these are affine expressions in \(B,D\). Clip them at zero to obtain natural outputs everywhere, preserving their boundary values. The factor wires are likewise affine on the large boundary. For the remaining finitely many small \(B\) use a finite lookup for the square root and its affine auxiliaries. The interior branch covers all off-boundary inputs in \(\cP\) without requiring that the selector distinguish the boundary.

If \(W_e=\varnothing\), the boundary forces \(n=\lfloor\sqrt B\rfloor\) for every \(B\). An affine function of \(B,D\) restricted to \(B=i^2,D=i^4\) gives a polynomial in \(i\) with only even powers. It agrees with \(i\) for at most four values. A finite list cannot suffice. The index set of this particular family is therefore exactly the nonemptiness set.
\end{proof}

This proves the remaining part of Theorem~\ref{thm:boundary}. Corollary~\ref{cor:binaryselector} makes no assertion of a general \(\Sigma^0_1\) upper bound on the binary domain.

\section{Counting points on the boundary}\label{sec:height}

We finish by strengthening the failure of binary containment. The construction separates the number of inputs accepted by an arbitrary enumeration from the number of its successful Diophantine witnesses.

\begin{theorem}[One unit of height]\label{thm:height}
Uniformly in \(e\) there are binary projections \(V_e\subseteq U_e\) of existential \emph{conjunctions} of linear constraints and upper products such that
\begin{equation}\label{eq:nest}
 \cI\subseteq V_e\subseteq U_e\subseteq\cP\cap\{B\ge1\}.
\end{equation}
The difference \(U_e\setminus V_e\) has exactly one point for each \(n\in W_e\), with effective decoding and a computable inverse on \(W_e\). Both sets are Zariski dense in the real plane and have identical convex hulls. Given any finite list of Presburger maps \(\N^2\to\N\), one can arrange equality of the two images under each listed map. The factors of all products may be required to be \(\rho\)-balanced for any fixed rational \(\rho>1\).
\end{theorem}

\begin{proof}
\emph{Coding a least budget.}
Fix a universal circuit for \(n\in W_e\) and let \(H(e,n,m)\) mean that a valid arithmetic evaluation exists with each wire at most \(m\), including the inputs and Diophantine witnesses. This predicate is decidable by bounded search and monotone in \(m\). Code a pair by
\begin{equation}\label{eq:budget}
                       B=(m+n)^2+n+C,\qquad C\ge2 .
\end{equation}
For each \(s=m+n\) its codes are in \([s^2+C,s^2+s+C]\). These intervals are disjoint, and \(n\) is recoverable from the offset in its interval. Thus the code is injective and effectively decodable on its image.

On the boundary \(D=B^2\) we want \(U_e\) to accept this code precisely for \(H(e,n,m)\), and \(V_e\) precisely for \(m\ge1\) and \(H(e,n,m-1)\). Pairing and evaluation can be imposed by additions, multiplications and linear constraints. Use a pairing output wire \(b_*\) for the right side of~\eqref{eq:budget}. Bound all ordinary wires, including the pairing wires, by \(B\). This is possible since \(m,n,m+n,(m+n)^2\) all fit in a genuine code. The evaluation budget applies only to the universal circuit. For the second presentation use a wire \(m'\) with \(m'+1=m\) as the budget. Each multiplication is implemented by Lemma~\ref{lem:sat}. Equality \(b_*=B\) on the boundary will be imposed below.

\emph{Filling the entire interior by a conjunction.}
Introduce \(\delta\in\{0,1\}\), impose \(B\ge1\) and \(D+\delta\le B^2\). Put \(q=1-\delta\). In the ordinary linear conditions for the circuit and code, replace every constant offset \(a\) by \(aq\), including \(e\), \(C\), and the one in \(m'+1=m\). Coefficients of variables are unchanged. Any constant used as a multiplication operand is first placed on a wire. Keep the bounds by the external \(B\) and the constraints~\eqref{eq:capacity}--\eqref{eq:moments} with their original scale \(B,D\). Introduce \(r\) by
\[
                         b_*+r=B
\]
and use another copy of the multiplication construction with operands \(r,q\) and prescribed output zero. These operands lie in \([0,B]\).

On the boundary \(\delta=0\), so all ordinary offsets are restored and the last multiplication forces \(r=0\). Hence the boundary tests are exactly as specified. In the strict interior take \(\delta=1\), \(q=0\), every ordinary wire zero and \(r=B\). The ordinary circuit constraints are then satisfied. For their products choose \(u_{\sigma\tau}=L^2D\). For the connecting gate with operands \(B,0\) use
\[
                         u_{\sigma\tau}=(L+\sigma)LD.
\]
These values satisfy the upper bounds, their sum is \(4L^2D\), and their alternating sum is zero. This includes the case \(D=0\). All side conditions remain linear or upper products and the factor ratios remain bounded as stated.

\emph{Difference and geometry.}
Monotonicity of \(H\) gives~\eqref{eq:nest}. For each \(n\in W_e\) only its least successful budget belongs to the difference. Bounded testing with increasing \(m\) finds it on that domain. No code occurs at \(B=1\). Both sets have convex hull
\[
                   \{(1,0)\}\ \cup\ \{(x,y)\in\R^2:x>1,\ y\ge0\}.
\]
Indeed \(\cI\) contains the integral horizontal base for \(B\ge1\), and interpolation between \((1,0)\) and \((M,M^2-1)\) gives height \((x-1)(M+1)\) at fixed \(1<x\le M\). These heights are unbounded as \(M\) grows. Zariski density follows because a polynomial vanishing on \(\cI\) has more than its degree in the second variable many roots on every sufficiently large integral vertical line. Its coefficients in that variable must all vanish identically.

\emph{Scalar Presburger observations.}
Fix one map on the list. By the proof of Lemma~\ref{lem:affine}, there are finitely many rational affine pieces, with Presburger domains obtained by projecting the linear components of the graph. Quantifier elimination describes these domains by Boolean combinations of affine inequalities and congruences. Let \(m\ge1\) be a common multiple of all their moduli.

On one piece write the linear part, up to a nonzero rational multiple, as \(\alpha B+\beta D\) for integers \(\alpha,\beta\) with \(\beta\ge0\), allowing both zero. Consider the fixed displacement
\[
  (h,k)=
  \begin{cases}
   (m\beta,-m\alpha)&\text{if }\beta>0,\\
   (0,-m)&\text{if }\beta=0 .
  \end{cases}
\]
It preserves the affine expression on that piece. For all sufficiently large \(B\), the point \((B+h,B^2+k)\) lies in \(\cI\), since \(2hB+h^2-k>0\). All congruences are preserved. Each affine inequality also has the same truth value as at \((B,B^2)\) for large \(B\). Indeed its evaluation there is a polynomial in \(B\), either constant with identically zero linear part in the two coordinates, or divergent in magnitude. The displacement changes the evaluation only by a fixed constant, zero in the constant case.

The thresholds are effective, for example by elementary polynomial root bounds. Choose \(C\) larger than all thresholds over all pieces of all the maps. Every added boundary point then has an interior representative with the same value for each map separately. The representatives for different maps can differ.
\end{proof}

\begin{corollary}\label{cor:index}
On nested pairs of binary projections the following classifications hold.
\begin{enumerate}[label=(\roman*)]
\item Equality is \(\PP\)-complete.
\item Finiteness and semilinearity of the difference are each \(\SSig\)-complete. Infinitude is \(\Pi^0_2\)-complete.
\end{enumerate}
The lower bounds hold with the additional promises of Theorem~\ref{thm:height}.
\end{corollary}

\begin{proof}
Membership is decidable. Equality is a universal test. Finiteness asks for a box containing every point of the difference. Semilinearity asks for a Presburger definition agreeing at every point. These give the upper bounds, with infinitude by complementation. For the lower bounds use emptiness and finiteness of \(W_e\). An infinite semilinear set has a nonconstant arithmetic ray. No such ray lies on the parabola, since a varying first coordinate produces a nonzero quadratic coefficient on squaring, and a constant first coordinate fixes the second. Thus semilinearity and finiteness coincide for the constructed differences.
\end{proof}

\begin{corollary}
There is no computable bound, as a function of two presentations, on the positive integral coefficients needed to distinguish unequal binary projections by a scalar linear image. This remains true on the nested pairs constructed above.
\end{corollary}

\begin{proof}
For a point \((b,d)\) in the difference, choose coprime positive integers \(a>d\) and \(c>b\), for instance sufficiently large consecutive integers. The integral fibre of \(aB+cD=ab+cd\) has steps \((c,-a)\). Only \((b,d)\) is nonnegative in that fibre. Thus some positive linear form distinguishes the sets. Proposition~\ref{prop:unary} makes each individual image comparison decidable. A computable bound would reduce equality to finitely many such comparisons, contrary to Corollary~\ref{cor:index}.
\end{proof}

\begin{remark}
Even if one allows arbitrary scalar Presburger functions as tests, there is no computable bound on the description length of a distinguishing test in a fixed effective syntax with finite alphabet. Given a bound, enumerate the finitely many formulas of that length or less, check total functionality by Presburger decision and compare the unary images by Proposition~\ref{prop:unary}. Positive linear forms already suffice to witness inequality.
\end{remark}

\section{Scope and further questions}

The cutoff theorem uses the entire Presburger domain twice. It preserves membership when replacing a sequence by another of the same limiting type, and supplies witnesses for every input on the new sequence. The boundary constructions show why the second step can fail on a nonlinear domain even when the formula for that domain is itself a single positive product test.

Three questions remain. Can the least sufficient cutoff be bounded explicitly in terms of presentation size with useful complexity guarantees? Is semilinearity of a \emph{single} existential projection decidable? The difference construction addresses two projections, and Corollary~\ref{cor:alg} gives only a semidecision procedure for a single one. Finally, what is the exact complexity of ambient selection on \(\cP\) itself without the additional free coordinates in Theorem~\ref{thm:promise}? Those coordinates let the input carry an entire arithmetic certificate while the square-root test varies independently.

\paragraph{AI disclosure.}
The text was generated primarily with AI assistance. AI was also used in developing the arguments, checking proof details, preparing the figure and reviewing the literature. The proofs have not been formally verified.

\end{document}